\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Odd parts of binary partitions and valuations of four-ary partitions},pdfauthor={Sarvesh Kapre},pdfsubject={Colored partitions and two-adic valuations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\vnu}{\nu_2}
\newcommand{\ph}{\varphi_4}

\newcommand{\odd}{\operatorname{odd}}
\newcommand{\sbin}{s_2}

\allowdisplaybreaks[2]
\title{Odd parts of binary partitions and valuations of four-ary partitions}
\author{Sarvesh Kapre\\[2pt]
  \normalsize Independent Researcher\\
  \small\href{https://sarveshkapre.com}{sarveshkapre.com}
  \quad\textbar\quad
  \href{https://orcid.org/0009-0002-9326-9895}{\small ORCID 0009-0002-9326-9895}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Ulas and \.Zmija conjectured that removing the power of two from certain colored binary partition counts leaves an odd part whose difference from one has bounded two-adic valuation. At the fixed parameter \(1023\) we prove that every valuation at least twelve occurs infinitely often. The witnesses lie on a single family of indices obtained by repeating three binary digits. A polynomial section operator and an integer induction on the precision give exact valuations along this family. For the corresponding four-ary partition counts we determine which positive color parameters give unbounded base-four valuations. They are precisely the parameters congruent to six modulo eight. In every other class we give an exact two-adic valuation formula and a finite automaton. These results disprove Conjecture 6.5 and establish the six assertions of Conjecture 6.6 for positive color parameters, with the valuation formula in part (5) understood at positive indices. We also give an infinite family violating the proposed numerical bound in the binary case and a partial classification for general prime-power bases. The two main results have machine-checked proofs based on the defining generating functions.
\end{abstract}

\section{Reading valuations from the digits of the index}
Let \(\N=\{0,1,\ldots\}\). Following Ulas and \.Zmija \cite{UZ}, define
\begin{equation}\label{product}
 D_{k,m}(x)=(1-x)^{-m}\prod_{i\ge0}(1-x^{k^i})^{-(k-1)m}
           =\sum_{n\ge0} S_{k,m}(n)x^n .
\end{equation}
Each coefficient stabilizes in the finite products. For \(m>0\) there are \(km\) colors for ones and \((k-1)m\) for every higher power of \(k\). In particular every count is positive. Write \(c_m(n)=S_{2,m}(n)\), \(\odd(a)=a/2^{\vnu(a)}\) for nonzero \(a\), and
\[
 u_m(n)=\vnu\big(\odd(c_m(n))-1\big),\qquad
 \varphi_k(a)=\max\{r:k^r\mid a\}\quad(a\ne0).
\]
Use \(+\infty\) at a zero argument in the extended valuation. Thus \(\ph(a)=\lfloor\vnu(a)/2\rfloor\) for \(a\ne0\).

In base two, the first question concerns the gap between two successive
nonzero bits of a partition count. Ulas and \.Zmija determined the position of the first
nonzero bit of \(c_m(n)\) in the case at issue \cite[Thm.~2.4]{UZ}.
The distance to the next nonzero bit is \(u_m(n)\) whenever the odd
part exceeds one. At \(m=1023\), the indices \(34\) and \(418\) give
the same first position, \(11\), and distances \(13\) and \(12\).
These two examples alone leave open the possibility of a larger
uniform bound. To decide boundedness we follow what happens when a
single three-digit block is repeated arbitrarily many times.

Selecting the even or odd coefficients of a generating function reads
one low binary digit. For the product in \eqref{product}, the unprocessed
digits still contribute a copy of the original series. Each repetition
of the block therefore acts by the same integer-linear operator on a
polynomial. Section~\ref{binary} gives a finite congruence for this
operator and lifts it one bit of precision at a time. This produces
infinitely many witnesses at each prescribed distance from \(12\)
onward, all with the first position fixed.

We classify all positive color parameters in base four. The logarithm
gives part of this classification in every prime-power base.
For \(k=p^a\) and \(n>0\), write \(n=p^h q\) with \(p\nmid q\).
The degree-\(n\) coefficient of \(\log D_{k,1}\) is
\(p^{a-(h\bmod a)}/q\). Put \(s=\nu_p(m)\). When \(s\ge a\) for \(p=2\),
or \(s\ge a-1\) for odd \(p\), the linear term in the exponential
series for \(D_{k,m}\) determines the exact valuation
\(s+a-(h\bmod a)\) (Theorem~\ref{primepower}). At base nine with
\(m=3\), for example, the 3-adic valuation is three or two according
as the index has an even or odd number of trailing ternary zeros.
In base four, the inverse series, the quadratic term, and a digit lift
for \(m\equiv6\bmod8\) give the remaining cases.

\subsection{Statements in the published notation}
The following is a mathematical transcription of \cite[pp.~658--659]{UZ}. The \href{https://github.com/sarveshkapre/colored-partition-valuations/releases/download/v1.0.1/github-supplement.zip}{supplement} contains a facsimile of the original wording. In particular, \(n+1\) in the two recurrence sequences and the coefficient of \(\vnu(2n)\) in part (5) are part of the statements.

\smallskip\noindent\textbf{Conjecture 6.5.}
For \(k\in\N_{+}\), \(m=2^{2k}-1\), the sequence \((u_m(n))_{n\in\N}\) is bounded. Immediately after the conjecture the authors propose the more precise inequality \(u_{2^{2k}-1}(n)\le 2k\).

\smallskip\noindent\textbf{Conjecture 6.6.} Put \(V_m(n)=\ph(S_{4,m}(n))\).
\begin{enumerate}
\item \(m\equiv6\bmod8\) implies that \((V_m(n))_{n\in\N}\) is unbounded.
\item \(m\not\equiv6\bmod8\) implies that \((V_m(n))_{n\in\N}\) is 4-automatic.
\item Set \(a_n=V_1(n+1)\). Then \(a_0=a_7=1,\ a_1=a_3=0\), and
\[
\begin{gathered}
a_{4n+2}=a_{4n},\qquad a_{8n+5}=a_{8n+3}=a_{8n+1}=a_{4n+1},\\
a_{16n+7}=a_{2n},\qquad a_{16n+15}=a_n .
\end{gathered}
\]
\item Set \(b_n=V_2(n+1)\). Then \(b_0=b_1=1,\ b_3=2\), and
\[
\begin{gathered}
 b_{4n+2}=b_{4n+1}=b_{4n},\qquad b_{8n+7}=b_{2n+1},\\
 b_{16n+11}=b_{16n+3}=b_{8n+3}.
\end{gathered}
\]
\item For \(s\ge2\),
\[
\begin{aligned}
\vnu(S_{4,2^s}(n))&=s+1+(\vnu(2n)\bmod2),\\
 V_{2^s}(n)&=\lfloor(s+1)/2\rfloor+((s+1)\vnu(2n)\bmod2).
\end{aligned}
\]
\item For \(s\ge3,\ m\in\N\), \(V_{2^s m+2^{s-1}}(n)=V_{2^{s-1}}(n)\).
\end{enumerate}
Part (5) requires \(n>0\) for the displayed residue of \(\vnu(2n)\) to be defined. At \(n=0\) the coefficient in \eqref{product} is \(1\). The other assertions include their indicated zero indices. Parts (1) and (2) do not restate the domain of \(m\). We prove them formally for positive color counts and discuss signed exponents separately in Section~\ref{signed}. In 6.5 the constant count at \(n=0\) gives a zero argument to the outer valuation. All counterexamples below have positive index and finite valuation.

\begin{theorem}\label{main65}
Let \(k_0=0,\ k_{j+1}=8k_j+6\), and \(n_j=34+64k_j\). For every \(v\ge12\) and every \(J\ge0\), there is a \(j\ge J\) such that
\[
 \vnu(c_{1023}(n_j))=11,\qquad u_{1023}(n_j)=v.
\]
In particular \(m=1023=2^{2\cdot5}-1\) disproves Conjecture 6.5. At \(n=34\) the two valuations are \(11\) and \(13\).
\end{theorem}
\begin{theorem}\label{main66}
Fix \(m>0\). The sequence \(V_m\) is unbounded precisely for \(m\equiv6\bmod8\). For \(n>0\) let \(h=\vnu(n)\). In every bounded class the exact value \(v=\vnu(S_{4,m}(n))\) is as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Parameter & Condition on \(h\) & \(v\)\\\midrule
\(4\mid m\) & all & \(\vnu(m)+2-(h\bmod2)\)\\
\(m\) odd & \(h\equiv0\bmod4\) & \(2\)\\
 & \(h\equiv1,2\bmod4\) & \(1\)\\
 & \(h\equiv3\bmod4\) & \(1+\vnu(m+1)\)\\
\(m\equiv2\bmod8\) & \(h=0\) & \(3\)\\
 & \(h\) odd & \(2\)\\
 & \(h>0\) even & \(4\)\\\bottomrule
\end{tabular}
\end{center}
A six-state deterministic automaton with output computes \(V_m\) in each bounded class.
\end{theorem}
The first theorem concerns the next nonzero bit of a binary count after its least significant nonzero bit. The latter bit was already determined in \cite[Thm.~2.4]{UZ}. The second theorem gives the base-four dichotomy at arbitrary positive color counts and explains the recurrences at one and two colors. Classical work on ordinary binary partitions \cite{Church,GMU}, uniformly colored prime-ary partitions \cite{UZ19,Zm23}, and \(m\)-ary overpartitions \cite{RS} gives essential comparisons. For instance \(D_{2,1}=\prod_{i\ge0}(1+x^{2^i})/(1-x^{2^i})\) by telescoping, so the binary product here is a power of the binary overpartition series. Sobolewski and Ulas \cite{SU} use odd units modulo eight for uniform colorings with \(2^k-1\) colors. The extra factor for ones in \eqref{product} changes the coefficients, and our fixed-parameter result determines arbitrarily large precisions. The level-dependent coloring of Goulden and Shuldiner \cite{GS} includes the product \eqref{product}, but their factorial coprimality hypothesis fails here at base four and at the binary parameter 1023. Here automaticity is in the finite-automaton sense of \cite{ASbook}. Results for valuations of an analytic function evaluated at the index \cite{Sob} have different hypotheses from those on coefficients of \eqref{product}. Section~\ref{verify} identifies the formal results.

\section{A block of digits for the binary problem}\label{binary}
For \(d=0,1\), let \(\Lambda_d\sum a_i x^i=\sum a_{2i+d}x^i\). Then
\(\Lambda_d\{f(x)g(x^2)\}=(\Lambda_d f)(x)g(x)\).
Put \(T=2/(1-x)\) and \(H=T-1=(1+x)/(1-x)\).
By cancelling the products in \eqref{product},
\(D_{2,m}(x)=H(x)^mD_{2,m}(x^2)\).
For a polynomial \(p\in\Z[T]\) one low digit therefore takes \(p\) to
\(\Lambda_d(H^mp)\). The constant coefficient of the remaining tail \(D_{2,m}\) is one. Reading all low digits of the index gives the count by evaluating the resulting polynomial at \(T=2\).

Here are polynomial rules for the calculation. In the quadratic algebra
\[
 R=\Z[T,W]/(W^2-2TW+2T)
\]
write each element uniquely as \(a+Wb\). On putting \(x=z^2\), the two values of \(W=2/(1-z)\) and \(2/(1+z)\) obey the displayed quadratic; in particular \(2/(1-z)=T(1+z)\). Consequently the even and odd sections of \(a+Wb\) in the variable \(z\) are respectively \(a+Tb\) and \(Tb\). To take a digit at \(m=1023\), form
\[
 Z_p=(W-1)^{1023}p(W)=a+Wb.
\]
The two sections of \(Wp(W)(W-1)^{1023}\), after division by \(T\), are
\[
 A_0p=a+(2T-2)b,\qquad A_1p=a+2Tb.
\]
Indeed \(W(a+Wb)=-2Tb+W(a+2Tb)\). Thus on states divisible by \(T\) the factor \(T\) persists and \(A_0,A_1\) are integer-linear maps on the remaining factor.

Read \(0,1,0,0,0,1\), the six low digits of 34, from the initial state 1 using the unnormalized sections. The last digit is odd, so the result is \(Tq\) for a polynomial \(q\). Put \(F=A_1A_1A_0\), with the rightmost map applied first, and write \(E(p)=p(2)\). After \(j\) additional copies of \(0,1,1\) the index is \(n_j\) of Theorem~\ref{main65}. Equivalently \(k_j=6(8^j-1)/7\). We have proved the exact integer identity
\begin{equation}\label{countorbit}
 c_{1023}(n_j)=2 E(F^j q).
\end{equation}

\begin{lemma}\label{seed65}
Coefficientwise in \(\Z[T]\), \(Fp\equiv E(p)\pmod4\) for every \(p\). Moreover
\[
 Fq=q+2^{22}w\quad\textnormal{with } E(w)\textnormal{ odd},\qquad
 E(q)\equiv1024+2^{23}\pmod{2^{24}} .
\]
\end{lemma}
\begin{proof}
On \(1,T,T^2,T^3\), the residues of \(F\) modulo four are \(1,2,0,0\).
For \(T^4r\), the first digit has input containing \(W^4=4T^2(W-1)^2\), so its image is zero modulo four. Integer linearity proves the first assertion on all polynomials. For the seed, the coefficient rows modulo \(2^{24}\) in ascending degree are
\[
\begin{array}{c|rr}
 i&q_i&(Fq)_i\\\hline
0&6292480&10486784\\
1,2&11534336&11534336\\
3&14680064&14680064\\
4&6291456&6291456\\
5,6&8388608&8388608\\
i\ge7&0&0
\end{array}
\]
In particular \(Fq-q\equiv2^{22}\pmod{2^{24}}\) as a polynomial. Division by \(2^{22}\) gives a polynomial congruent to 1 modulo four. Evaluating the first column at 2 gives the claimed residue.

For reproducibility, each of the four small rows and both columns of this table can be obtained by the following finite recurrence, with every coefficient reduced modulo the chosen modulus. To multiply pairs \((a,b),(c,d)\) set \(s=2Tbd\) and return \((ac-s,ad+bc+s)\). Starting at \((1,0)\), square and then multiply by \((-1,1)\) ten times. This gives the pair for exponent \(2^{10}-1\). For a row \(p\), evaluate \(p(W)\) from high degree to low, starting at \((0,0)\); at coefficient \(v\) replace \((a,b)\) by \((v-2Tb,a+2Tb)\). Multiply by the exponent pair and take the indicated section. For the seed retain the second component at the last odd digit. For \(F\) apply the three normalized sections. Trimming zero high coefficients changes no residue. These rules use full polynomial products; the zero tail in the table is part of the calculation.
\end{proof}

\begin{lemma}\label{double}
For each \(b\ge22\) there are \(N\ge0,\ L>0\), and \(w\in\Z[T]\) with \(E(w)\) odd such that
\[
 F^{N+L}q-F^Nq=2^b w.
\]
For all \(j\ge N\), the difference \(E(F^{j+L}q)-E(F^jq)\) is \(2^b\) times an odd integer.
\end{lemma}
\begin{proof}
Take \(N=0,L=1\) in Lemma~\ref{seed65}. If the polynomial identity holds, shift it by \(F\) and by \(F^{L+1}\) and add. The new difference from \(N+1\) to \(N+1+2L\) is
\[
 2^b\{Fw+F^{L+1}w\}.
\]
Evaluation is preserved modulo four by \(F\), and \(Fp\) is a constant polynomial modulo four. Thus both summands in braces are the same odd constant \(E(w)\) modulo four. Half their sum is an integer polynomial with odd evaluation. This is the induction step. Applying \(F^{j-N}\) to the initial identity at level \(b\) proves the last assertion, since it preserves the parity of the evaluation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main65}]
Set \(f_j=E(F^jq)\). All \(f_j\) are \(1024\bmod 2^{22}\): each successive difference is a translate of \(2^{22}w\), and \(f_0\) has the required residue. We prove inductively that \(f_j\equiv1024\bmod 2^b\) occurs arbitrarily far out for every \(b\ge22\). Given a cutoff, take such a \(j\) beyond both it and \(N\) in Lemma~\ref{double}. The two integers \((f_j-1024)/2^b\) and \((f_{j+L}-1024)/2^b\) differ by an odd number. One is even, yielding the induction hypothesis at \(b+1\); the other is odd, yielding \(\vnu(f_i-1024)=b\) at one of the two indices. For \(b=22+t\) the corresponding count by \eqref{countorbit} is
\[
 2048\big(1+2^{12+t}d\big),\qquad d\textnormal{ odd}.
\]
The parenthesis is odd, and its difference from one has exact valuation \(12+t\). At \(j=0\), the residue in Lemma~\ref{seed65} gives \(b=23\) exactly, hence \(u_{1023}(34)=13\). Finally \(n_j\) tends to infinity with \(j\).
\end{proof}

\section{Valuations in base four}\label{four}
\subsection{The linear term of the logarithm}
We begin with a calculation that covers the highly divisible parameters for any prime-power base.
\begin{theorem}\label{primepower}
Let \(k=p^a,\ a\ge1,\ m>0,\ s=\nu_p(m)\). If \(p=2\) assume \(s\ge a\); if \(p\) is odd assume \(s\ge a-1\). For every \(n>0\),
\[
 \nu_p(S_{p^a,m}(n))=s+a-(\nu_p(n)\bmod a).
\]
Consequently the sequence is bounded and \(p\)-automatic, including its value zero at index zero.
\end{theorem}
\begin{proof}
Write \(n=p^h q,\ p\nmid q\) and \(l=\lfloor h/a\rfloor\). In \(\Q[[x]]\),
\[
 [x^n]\log D_{k,1}=
 \frac{1+(k-1)\sum_{i=0}^l k^i}{n}=\frac{p^{a-(h\bmod a)}}q .
\]
Thus the positive-degree coefficients lie in \(p\Z_{(p)}\), where denominators in \(\Z_{(p)}\) are prime to \(p\). The degree-\(j\) exponential term in \(\exp(m\log D_{k,1})\) lies coefficientwise in \(p^{j(s+1)-\nu_p(j!)}\Z_{(p)}\). For \(j\ge2\), Legendre's formula gives \(\nu_p(j!)\le j-1\). For odd \(p\) it gives \(\nu_p(j!)\le j-2\), directly at \(j=2\) and from \((j-1)/(p-1)\) at \(j\ge3\). The bounds on \(s\) make the exponent at least \(s+a+1\) in all higher terms. Only finitely many terms enter each coefficient. The linear term has the asserted valuation. A finite automaton reading base-\(p\) digits counts trailing zeros modulo \(a\), resetting the count at each nonzero digit and remembering whether a nonzero digit has occurred.
\end{proof}

Set \(D_m=D_{4,m}\), \(h=\vnu(n)\) and \(q=n/2^h\) from now on. Write \(L=\frac12\log D_1\). The calculation above gives
\begin{equation}\label{ell}
 [x^n]L=2^{1-(h\bmod2)}/q .
\end{equation}
For \(4\mid m\), Theorem~\ref{primepower} gives the first row of Theorem~\ref{main66}.

\subsection{The inverse series and odd colors}\label{oddcolors}
Let \(m\) be odd, \(m>0\), and \(b=\vnu(m+1)\). All exponential terms of order at least two in \(D_{m+1}\) vanish modulo \(2^{2b+1}\), hence modulo \(2^{b+2}\). Meanwhile
\[
 D_{-1}=(1-x)\prod_{i\ge0}(1-x^{4^i})^3\equiv1\pmod2:
\]
the cubed factors reduce to digit polynomials \(1+z+z^2+z^3\), with \(z=x^{4^i}\). Together they generate \(1/(1-x)\) modulo two. As \(D_m=D_{-1}D_{m+1}\), this gives
\begin{equation}\label{inverse}
 D_m\equiv D_{-1}+2(m+1)L\pmod{2^{b+2}} .
\end{equation}
The coefficient \(P_n=[x^n]D_{-1}/(1-x)\) is the product of the weights of the base-four digits of \(n\), with weights \(w_0,w_1,w_2,w_3=1,-3,3,-1\), respectively. For \(n=4^t(4u+r)\), \(1\le r\le3\),
\[
 [x^n]D_{-1}=P_n-P_{n-1}=P_u(w_r-(-1)^t w_{r-1}).
\]
For even \(t\) the three parentheses are \(-4,6,-4\), and for odd \(t\) they are \(-2,0,2\). Since \(P_u\) is odd, the inverse coefficient has valuation 2 when \(h\equiv0\bmod4\), valuation 1 when \(h\equiv1,2\bmod4\), and vanishes when \(h\equiv3\bmod4\). In the first case \([x^n]L\) is even, so \eqref{inverse} preserves valuation 2 even at \(b=1\). In the next two classes it preserves valuation 1. In the final case \([x^n]L\) is odd and the answer is \(b+1\).

\subsection{Twice an odd number of colors}
Write \(m=2u\) with \(u\) odd. Expanding \(\exp(4uL)\) gives
\begin{equation}\label{twice}
 D_{2u}\equiv1+4uL+8u^2L^2\pmod{32}.
\end{equation}
Indeed \(2j-\vnu(j!)\ge j+1\) for \(j\ge4\), and the exponent at \(j=3\) is 5. When \(h\) is odd the linear term has valuation 2 and the quadratic term is divisible by eight. When \(h=0\) the linear term has valuation 3, and the square has even coefficient at the odd index \(n\). This gives valuation 3 there.

For even \(h\ge2\), split \(L=L_{\mathrm{odd}}+L_{\mathrm{even}}\) according to the parity of the \emph{index valuation}. The coefficients of \(L_{\mathrm{even}}\) are even, so \(L^2\equiv L_{\mathrm{odd}}^2\bmod4\). The diagonal at \(n/2\) contributes 1 modulo four. For \(i<j,\ i+j=n\) with both valuations odd they must be equal, say \(w<h\): unequal valuations would make \(h\) their odd minimum. Each such pair contributes 2 modulo four. If \(w\le h-3\), the smaller odd summand after division by \(2^w\) ranges from 1 to below \(n/2^{w+1}\), giving \(n/2^{w+2}\) choices, an even number. If \(w=h-1\) there are \((q-1)/2\) choices. Hence \([x^n]L^2\equiv q\bmod4\). As \(q^{-1}\equiv q\bmod4\), \eqref{twice} gives \(S_{4,2u}(n)\equiv8qu(1+u)\bmod32\). For \(u\equiv1\bmod4\) its valuation is exactly 4, completing the bounded rows of the table.

\subsection{An invariant for the exceptional parameters}\label{exceptional}
Put \(y=(1-x)^{-1}\), \(H=2y-1\) and \(A_d^{(e)}g=\Lambda_d(H^eg)\), working here with the variable \(y\). Fix \(m\equiv6\bmod8,\ m>0\). Direct cancellation in \eqref{product} gives
\[
 D_m(x)=H(x)^{2m}H(x^2)^mD_m(x^4).
\]
Reading low binary digits alternates \(e=2m,m\), beginning with \(2m\). Indeed \(\Lambda_d\) pulls an \(x^2\)-series out of the product. The unused tail (also at odd lengths) has constant coefficient 1, so the value of a final section polynomial at \(y=1\) is the actual coefficient for that digit word.

For \(\ell\ge0\), the polynomials \(J_{\ell,d}=\Lambda_d(y^\ell)\) obey
\[
 J_{\ell,d}=2yJ_{\ell-1,d}-yJ_{\ell-2,d}\quad(\ell\ge2),\qquad
 (J_{0,0},J_{0,1})=(1,0),\quad J_{1,0}=J_{1,1}=y .
\]
To see this, set \(z^2=x\). The sections are the half-sum and the difference divided by \(2z\) of \((1-z)^{-\ell}\) and \((1+z)^{-\ell}\); the two bases have sum \(2y\) and product \(y\). Induction gives
\begin{equation}\label{weights}
 [y^i]J_{\ell,d}=0\quad(\ell>2i),\qquad
 2^{\max(0,2i-\ell-1)}\mid [y^i]J_{\ell,d}.
\end{equation}
For the first property use the recurrence at \(i-1\); for the second, its first term contributes a factor two and the second already has the required weight.

Let \(\mathcal L\) be the lattice of polynomials \(g=\sum_{i\ge1}g_i y^i\) with \(2^{i-1}\mid g_i\). For input in \(\Z+\mathcal L\), the binomial coefficients of \(H^e\) show that the product at degree \(\ell\) is divisible by \(2^{\max(0,\ell-1)}\). Thus the output at degree \(i\ge1\) is divisible by \(2^{2i-2}\): for \(1\le\ell<2i\) the two weights add to \(2i-2\), and at \(\ell=2i\) the product alone suffices. The term \(\ell=0\) contributes only to the constant. Both operators preserve a zero polynomial constant, and the odd section always has zero constant.

Impose the further conditions
\begin{equation}\label{shape}
 g_1\equiv0\pmod2,\qquad g_2\equiv2\pmod4,\qquad g_3\equiv0\pmod8 .
\end{equation}
Every coefficient of such \(g\in\mathcal L\) is even. For even \(e\), \(H^e\equiv1\bmod4\), so \(H^eg\equiv g\bmod8\). Modulo eight only \(g_1y+g_2y^2\) matters. The sections of \(y^2\) are \(2y^2-y\) and \(2y^2\). Choose \(d=0\) if \(g_1\equiv2\bmod4\) and \(d=1\) otherwise. The first output coefficient is then divisible by four and the second is \(2g_2\equiv4\bmod8\). For \(i\ge3\) the bound \(2^{2i-2}\) above applies. Consequently \(A_d^{(e)}g/2\) lies in \(\mathcal L\) and satisfies \eqref{shape} again.

A finite seed calculation supplies the starting state. Use \(N=48\) at \(m\equiv6\bmod16\) and \(N=12\) at \(m\equiv14\bmod16\). Apply the low digits of \(N\) to 1. The resulting \(f\) has zero constant and satisfies
\[
 f_1\equiv0\pmod{64},\quad f_2\equiv64\pmod{128},\quad
 f_3\equiv f_4\equiv0\pmod{256},\quad f_5\equiv0\pmod{512}.
\]
For an explicit verification use the two recurrences for \(J_{\ell,d}\), working modulo 512. For each input monomial \(y^i\) sum
\[
 \sum_{j=0}^{\min(e,8)}(-1)^{e-j}2^j \binom{e}{j}J_{i+j,d}
\]
and retain degrees 0 through 5. Higher output degrees vanish modulo 512 by \eqref{weights} and the product bound. Since \(H^2\equiv1\bmod4\), seven further squarings give \(H^{256}\equiv1\bmod512\). It suffices to iterate the two short words for \(m=6,14,\ldots,254\); the supplement gives all 32 output rows. An odd digit supplies the exact zero constant. For \(i\ge6\), \(2i-2\ge5+i-1\). Hence \(f/32\in\mathcal L\) and satisfies \eqref{shape}. Each chosen additional digit gains another factor two. Evaluation at 1 gives an even number after normalization, so after \(t\) digits the positive index has count divisible by \(2^{6+t}\). Positivity rules out a zero count. This proves unboundedness of \(V_m\).

\subsection{The automaton and the six conclusions}
For a nonzero index remember \(h=0\) or, for \(h>0\), its residue modulo four. Add one initial state for zero. On appending a most-significant-first base-four digit, a 1 or a 3 resets \(h\) to zero, a 2 sets it to 1, and a 0 increases it by 2 for a nonzero prefix. An all-zero prefix remains in the initial state. Give a nonzero state half the table entry rounded down, and the initial state output zero. This proves (2), and the finite output range gives boundedness. Section~\ref{exceptional} proves (1).

For (3) the outputs for the valuation of \(n+1\) modulo four are \(1,0,0,1\) in order. The shifted indices \(4n+3,4n+1\) are odd. The four shifted indices \(8n+6,8n+4,8n+2,4n+2\) have valuations \(1,2,1,1\). The indices \(16n+8,2n+1\) have valuations 3 and 0, with equal outputs. Finally \(16(n+1)\) adds four to \(h\). These comparisons and \(n=0,7,1,3\) give all the claimed identities. For (4) the output is 2 exactly at positive even \(h\), and otherwise 1. The three shifted indices \(4n+3,4n+2,4n+1\) have output 1; \(8(n+1)\) and \(2(n+1)\) have positive valuations differing by two; \(16n+12,16n+4,8n+4\) all have valuation 2. This proves the recurrences and the three initial values.

For (5) the first row gives \(s+2-(h\bmod2)=s+1+((h+1)\bmod2)\). Taking the integer part after division by two gives the second formula by distinguishing the parities of \(s+1\) and \(h+1\). For (6) the parameters have the same valuation \(s-1\ge2\), so the underlying two-adic valuations coincide for every positive \(n\); the two constant coefficients are both 1. This proves Theorem~\ref{main66} and all six parts.

\section{Further consequences}\label{extended}
\subsection{A varying-parameter family for the numerical bound}
The next theorem uses the same count at index 34 but a different mechanism. It concerns the proposed numerical bound, which is stronger than boundedness at a fixed color count.
\begin{theorem}\label{vary}
There are infinitely many distinct positive even \(r\) for which \(u_{2^r-1}(n)>r\) at a positive index \(n\). Explicitly take \(s=2^j,\ j\ge2\), \(n=2^{s+2}+2\), and \(r=s(s-1)/2+2s\).
\end{theorem}
\begin{proof}
Write \(C=D_{2,1}\), \(T_0(x)=\prod_{i\ge0}(1-x^{2^i})=\sum_{j\ge0}t_j x^j\), with \(t_j=(-1)^{\sbin(j)}\) and \(\sbin(j)\) the sum of the binary digits. Then \(f=C^{-1}=(1-x)T_0\). Set
\[
 U(x)=\sum_{n\ge1}\frac{x^n}{\odd(n)},\qquad
 A(n)=[x^n]f(x)U(x).
\]
Here all divisions below may be read in \(\Z_{(2)}\). By the logarithm calculation with \(k=2\), \(\log C=2U\). For \(r\ge2\), expand \(C^{2^r-1}=f\exp(2^{r+1}U)\). After subtracting 1 in the exponential and dividing by \(2^{r+1}\), its first two terms are \(U+2^r U^2\) modulo \(2^{r+1}\). For \(j\ge3\) the exponent in the remaining term is at least \((j-1)(r+1)-(j-1)\ge r+1\).

If \(\vnu(n)\) is odd, then \(n\) is positive and even and \(t_n=t_{n-1}\), by the binary carry rule. Hence \([x^n]f=0\). Also \(f\equiv1\bmod2\), since every \(t_j\) is odd. We have \(U\equiv x/(1-x)\bmod2\); at such \(n\), \(A(n)\) and \([x^n]fU^2\) are odd. Consequently
\begin{equation}\label{harmonic}
 \frac{c_{2^r-1}(n)}{2^{r+1}}\equiv A(n)+2^r\pmod {2^{r+1}},
\end{equation}
and the quotient is an odd integer. In particular \(u_{2^r-1}(n)>r\) if \(\vnu(A(n)-1)=r\). The integer counts here exceed \(2^{r+1}\) for the indices in the theorem: even the partitions using just ones number \(\binom{2(2^r-1)+n-1}{n}>2^{r+1}\) for \(r\ge2,\ n\ge2\).

For \(s\ge1\) put \(N=2^s\), \(n=4N+2\), and let \(e\) be the least even integer \(\ge s\). We claim
\begin{equation}\label{momentval}
 \vnu(A(4N+2)-1)=s(s-1)/2+s+e+1-\sbin(e).
\end{equation}
To compute the double section, put \(M(x)=\sum_{i\ge0}x^i/(2i+1)\), \(M_0(x)=\sum x^i/(4i+1)\) and \(M_1(x)=\sum x^i/(4i+3)\), with the last two sums starting at zero. From \(U(x)=U(x^2)+xM(x^2)\) and \(T_0(x)=(1-x)T_0(x^2)\) the even section of \(fU\) is \((1+x)T_0U-2xT_0M\). Its odd section is
\[
 T_0\{(1-x)M-2M_0+2xM_1\},
\]
using \((1+x)T_0(x)=f(x^2)\). Common denominators show the expression in braces equals \(1-\sum_{i\ge0} R(i)x^i\), where
\[
 R(z)=\frac1{(2z+1)(4z+1)}+\frac1{(2z-1)(4z-1)}
 =\frac4{1-16z^2}-\frac2{1-4z^2}.
\]
Since \(t_N=-1\) and \(R(0)=2\), the coefficient of \(x^N\) is \(1-\sum_{b<N}t_bR(N-b)\). The two-adically convergent expansion of \(R(z)\) at any integer \(z\) has only even degrees \(d\), with coefficient \(2^{d+1}(2^{d+1}-1)\).

Consider \(P_{s,d}=\sum_{b<N} t_b(N-b)^d\). Write \(b=\sum_{i<s}\epsilon_i2^i\) and sum the multinomial expansion over all \(\epsilon_i\in\{0,1\}\) with alternating signs. Every surviving term uses every step \(2^i\) at least once. Hence \(P_{s,d}=0\) for \(d<s\); otherwise the steps supply at least \(s(s-1)/2\) factors of two. For exponents \(d_0+\cdots+d_s=d\) in a surviving term, at least \(s\) exponents are positive. Legendre's formula gives multinomial valuation \(\sum \sbin(d_i)-\sbin(d)\ge s-\sbin(d)\). Thus
\[
 \vnu(P_{s,d})\ge s(s-1)/2+s-\sbin(d).
\]
At \(d=s\) equality follows from \(P_{s,s}=s!\prod_{i<s}2^i\).
At \(d=s+1\) the extra power comes either from \(N\) or from a second occurrence of one step. The expansion gives
\[
 P_{s,s+1}=(s+1)!\prod_{i<s}2^i
       \left(N-\tfrac12\sum_{i<s}2^i\right)
     =(s+1)!\prod_{i<s}2^i\,(N+1)/2 .
\]
Thus the bound is exact at \(d=e\) also when \(s\) is odd. Including the coefficient from \(R\) gives the right side of \eqref{momentval}. For later even \(d\), the excess in the lower bound is
\(d-e-\sbin(d)+\sbin(e)\ge d-e-\sbin(d-e)>0\),
because \(d-e\) is positive even. The unique term of lowest valuation proves \eqref{momentval}. This calculation uses the classical Thue--Morse power-sum cancellation \cite{AS}; the rational weight \(R\) selects its first contributing even degree here.

For \(s=3\), the right side of \eqref{momentval} is 10 and \(n=34\). For \(s=2^j,\ j\ge2\), it is \(r=s(s-1)/2+2s\). These even values are strictly increasing. Apply \eqref{harmonic} to finish.
\end{proof}

\subsection{Scope of Problem 6.7 and signed exponents}\label{signed}
Problem 6.7 of \cite{UZ} asks, for fixed \(p^a\), which positive \(m\) yield a \(p\)-automatic (or bounded) sequence \(\nu_p(S_{p^a,m}(n))\). For base four, Theorem~\ref{main66} answers both questions: a binary automaton can remember the same trailing valuation classes, resetting on a 1 and increasing \(h\) by 1 on a 0 after the first 1. The exceptional valuations are unbounded. For general prime powers, Theorem~\ref{primepower} supplies sufficient conditions. At \(a=1\) this recovers the odd-prime case and the even-color binary case of \cite[Thms.~2.4, 3.5]{UZ}. The general question outside the stated ranges, apart from these established prime cases and our complete base-four case, is left open here.

For clarity about the implicit parameter in 6.6(1)--(2), the same conclusions extend in a written argument to negative exponents if one applies \(\ph\) to the absolute value and allows \(+\infty\) as an output. Indeed \(D_1\equiv1\bmod2\), since its inverse has this property. Repeated squaring yields \(D_1^{2^j}\equiv1\bmod 2^{j+1}\), also for the inverse of this power. For given \(j\), choose a positive \(M\equiv m\bmod 2^j\). Then all coefficients of \(D_M\) and \(D_m\) agree modulo \(2^{j+1}\). If \(m\equiv6\bmod8\), choose \(j\) arbitrarily large and \(j\ge3\); a witness to arbitrarily high divisibility for \(D_M\) yields the prescribed divisibility for \(D_m\). If \(m\ne-1\) is in a bounded class, choose \(j\) large enough to preserve \(\vnu(m)\) and \(\vnu(m+1)\) where needed, and greater than the largest table entry. The finite exact valuations now transfer simultaneously at every index. For \(m=-1\), the digit product in Section~\ref{oddcolors} gives base-four outputs \(1,0,0,+\infty\) in the four residue classes of \(h\bmod4\) in order. The automaton has a finite alphabet containing the additional symbol \(+\infty\). The supplied Lean classification uses natural color counts.

\section{Formal and computational verification}\label{verify}
The Lean development starts from the partition coefficients. In base two it proves equality with the truncated colored Euler product whenever \(n<2^h\), where the \(h\) part sizes are \(2^0,\dots,2^{h-1}\). An additional unit-size factor supplies the second set of colors for ones. The analogous base-four result uses \(n<4^h\), \(3m\) colors per part size and \(m\) further colors for ones. Positivity in base four identifies the formal \(\lfloor\vnu(S)/2\rfloor\) with the largest power of four dividing \(S\). The binary witnesses have positive finite outer valuation. An explicit theorem transports them to the convention \(\nu_2(0)=+\infty\) used in the published paper.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical assertion & Lean declaration\\\midrule
Binary Euler product & \texttt{OddPart.from\_product}\\
Every exact level in the binary block & \texttt{OddPart.exact\_block\_values}\\
Finite witnesses, extended valuation & \texttt{Publication.finite\_witnesses}\\
Negation of boundedness & \texttt{OddPart.conjecture65\_false}\\
Base-four Euler product & \texttt{BaseFour.S\_from\_Euler\_product}\\
Divisibility interpretation of \(\ph\) & \texttt{BaseFour.four\_dvd\_iff}\\
Unboundedness and automaton & \texttt{BaseFour.partOne}, \texttt{BaseFour.automatic}\\
All six assertions & \texttt{BaseFour.conjecture\_6\_6}\\
\bottomrule
\end{tabular}
\end{center}
For binary odd parts the formal proof uses Lemmas~\ref{seed65} and~\ref{double}. For the bounded base-four classes the Lean proof supplies a second derivation of the table. It checks finite polynomial section tables for \(m=1,2,3,4,10\) and proves closure under both digit transitions. Lifting \(D_4\) under squaring and multiplication by odd exponents gives the result for \(4\mid m\); congruences between color parameters and the inverse digit product transfer the other rows. In the exceptional class it uses the polynomial coordinate \(2y\). A uniform congruence for its sections reduces entry into the invariant to four residues modulo 32, and an exact lifting lemma handles every further digit. These formal proofs establish the same coefficient statements as the paper proofs.

Theorem~\ref{vary}, the signed-parameter extension, and Theorem~\ref{primepower} beyond the base-four specializations are written proofs. The binary automaton interpretation of the base-four classification in Problem~6.7 is a written corollary of the formal valuation table. The computational supplement provides the complete Lean sources, proof replay commands, pinned dependencies, declaration-level axiom reports, and independent integer calculations. One such calculation forms the finite Euler products, giving \(u_{1023}(34)=13\) and \(u_{1023}(418)=12\). Another uses digit sections and independently compares \(8192\) small base-four coefficients to direct counts. Numerical tests of the written extensions are recorded separately.

\section*{Statements and Declarations}
\paragraph{Contributions and computational support.}
Sarvesh Kapre directed the research. OpenAI ChatGPT and OpenAI Codex contributed substantially to the discoveries, proofs, Lean formalization, calculations and writing. The formal checks and integer computations ran locally. Lean checked the two main results, and Nanoda independently replayed the proof terms.

\paragraph{Competing interests.}
Sarvesh Kapre is employed by OpenAI and conducted this research in a personal capacity.

\paragraph{Data and code availability.}
The supplement includes the Lean sources, certificates and verification logs. Its research record documents the methodology following AGMAI~\cite{AGMAI}. \url{https://github.com/sarveshkapre/colored-partition-valuations}


\begin{thebibliography}{99}
\bibitem{AGMAI}
Advisory Group on Mathematics and Artificial Intelligence: Responsible Release of AI-Generated Mathematics (29 September 2026). \url{https://agmai.org/general-sep29/}
\bibitem{AS}
Allouche, J.-P., Shallit, J.: The ubiquitous Prouhet--Thue--Morse sequence. In: Ding, C., Helleseth, T., Niederreiter, H. (eds.) \emph{Sequences and Their Applications}, pp.~1--16. Springer (1999). \url{https://doi.org/10.1007/978-1-4471-0551-0_1}
\bibitem{ASbook}
Allouche, J.-P., Shallit, J.: \emph{Automatic Sequences: Theory, Applications, Generalizations}. Cambridge University Press (2003). \url{https://doi.org/10.1017/CBO9780511546563}
\bibitem{Church}
Churchhouse, R.F.: Congruence properties of the binary partition function. Proc. Cambridge Philos. Soc. \textbf{66}, 371--376 (1969). \url{https://doi.org/10.1017/S0305004100045072}
\bibitem{GMU}
Gawron, M., Miska, P., Ulas, M.: Arithmetic properties of coefficients of power series expansion of \(\prod_{n=0}^{\infty}(1-x^{2^n})^t\) (with an Appendix by Andrzej Schinzel). Monatsh. Math. \textbf{185}, 307--360 (2018). \url{https://doi.org/10.1007/s00605-017-1041-2}
\bibitem{GS}
Goulden, I.P., Shuldiner, P.: Characterizing the number of coloured \(m\)-ary partitions modulo \(m\), with and without gaps. Discrete Math. \textbf{341}, 1210--1214 (2018). \url{https://doi.org/10.1016/j.disc.2018.01.017}
\bibitem{RS}
R{\o}dseth, {\O}.J., Sellers, J.A.: On \(m\)-ary overpartitions. Ann. Comb. \textbf{9}, 345--353 (2005). \url{https://doi.org/10.1007/s00026-005-0262-6}
\bibitem{Sob}
Sobolewski, B.: On \(k\)-regularity of sequences of valuations and last non-zero digits. Ramanujan J. \textbf{61}, 1151--1195 (2023). \url{https://doi.org/10.1007/s11139-023-00710-8}
\bibitem{SU}
Sobolewski, B., Ulas, M.: Values of binary partition function represented by a sum of three squares. Results Math. \textbf{78}, 188 (2023). \url{https://doi.org/10.1007/s00025-023-01966-8}
\bibitem{UZ19}
Ulas, M., \.Zmija, B.: On \(p\)-adic valuations of colored \(p\)-ary partitions. Monatsh. Math. \textbf{188}, 351--368 (2019). \url{https://doi.org/10.1007/s00605-018-1227-2}
\bibitem{UZ}
Ulas, M., \.Zmija, B.: On \(p\)-adic valuations of certain \(m\) colored \(p\)-ary partition functions. Ramanujan J. \textbf{55}, 623--660 (2021). \url{https://doi.org/10.1007/s11139-020-00256-z}
\bibitem{Zm23}
\.Zmija, B.: Arithmetic properties of colored \(p\)-ary partitions. Acta Math. Hungar. \textbf{171}, 53--66 (2023). \url{https://doi.org/10.1007/s10474-023-01382-y}
\end{thebibliography}
\end{document}